\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\hypersetup{pdftitle={Mean exceedance for Bernoulli sums with two equal exceptional weights},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\file}[1]{\nolinkurl{#1}}
\PaperTitle{Mean exceedance for Bernoulli sums with two equal exceptional weights}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{31 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let $n\ge1$ and let $a,b\ge0$ satisfy $2a+nb=1$.
For independent Bernoulli$(p)$ variables we give a proof that
$\Pp[a(B_0+B_1)+b\sum_{i=2}^{n+1}B_i\ge p]\ge p$ for
$0\le p\le1/3$, with strict exceedance inside that interval.
The two distinguished weights may be larger or smaller than the common
remaining weight. The main comparison uses a binomial median to control
the middle of three conditional tails, and reflected masses to compare
the outer tails. A capacity reduction leaves only three smaller ratios;
an exact comparison with equal weights resolves the half-integer case.
Together with the earlier one-exceptional-weight result, this covers
two-valued vectors with a positive-value class of multiplicity at most two.
\end{abstract}
\PaperAssuranceStatus{The theorem, corollary and new supporting arguments are
provisional candidate results. They have written proofs, adversarial AI
examination and exact finite checks; those checks do not establish the
infinite parameter range. No qualified human mathematical examination or
formal verification is recorded. The analytic arguments still need
complete mechanical checking or qualified human critical examination
before the results can be treated as established.}

\section{Introduction and main result}

For nonnegative weights $w_i$ summing to one and independent
$B_i\sim\operatorname{Bernoulli}(p)$, Milojevi\'c and Sudakov~\cite{ms}
conjecture the mean-exceedance inequality
\begin{equation}\label{eq:general}
 \Pp\!\left[\sum_iw_iB_i\ge p\right]\ge p,
 \qquad 0\le p\le\tfrac13.
\end{equation}
We treat two equal distinguished coordinates and an arbitrary number
of equal remaining coordinates. We call the latter the ordinary weights;
there is no assumption that they are small.

\begin{theorem}\label{thm:main}
Let $n\ge1$ be an integer, $a,b\ge0$, and $2a+nb=1$.
For independent Bernoulli$(p)$ variables $B_0,\ldots,B_{n+1}$,
\begin{equation}\label{eq:main}
 \Pp\!\left[a(B_0+B_1)+b\sum_{i=2}^{n+1}B_i\ge p\right]\ge p
 \qquad(0\le p\le\tfrac13).
\end{equation}
Moreover, the event inside the probability may be replaced by strict
exceedance when $0<p<1/3$.
\end{theorem}

The strict conclusion concerns the event $S>p$; it asserts
$\Pp[S>p]\ge p$, not a strict inequality between probabilities.
Theorem~\ref{thm:main} concerns arbitrary support on a restricted weight
shape. Its class contains vectors of every support size, complementing the
finite-support result~\cite{seven}. The one-exceptional-weight
theorem~\cite{one} supplies a distinct family: one arbitrary weight
and many equal others need not have the new shape.
The following union of their scopes is an immediate consequence.

\begin{corollary}\label{cor:union}
The non-strict inequality~\eqref{eq:general} holds for every finite
nonnegative normalized weight vector whose positive entries take one
value, or take exactly two values at least one of which occurs at most
twice. This is a candidate consequence inheriting the status of its
two constituent results.
\end{corollary}
\begin{proof}
Discard zero coordinates. For at least three equal positive weights,
use Theorem~\ref{thm:main} with $a=b$ and $n$ two less than the support
size. For one or two positive weights, add zero coordinates and use
the $a=0$ or $b=0$ case of the same theorem. Thus this branch includes
the non-strict $p=1/3$ endpoint. If there are exactly two positive values,
a singleton value class is the earlier one-exceptional-weight
theorem~\cite[Theorem~1]{one}; a class of size two is
Theorem~\ref{thm:main}. The corollary asserts the non-strict event in
\eqref{eq:general} throughout the closed bias interval.
\end{proof}

The intended reader knows elementary probability and binomial laws.
The main difficulty is comparing three shifted tails, since conditioning
on an exceptional coordinate moves the threshold away from the mean.
Merging the two coordinates has no fixed sign: with conditional tails
$T_0,T_1,T_2$, the original probability minus the merged probability
is $p(1-p)(2T_1-T_0-T_2)$. Our comparison controls $T_1$ by a median
and compares $T_0$ to the complementary lower tail of $T_2$.
This proves the bound for every real ratio $a/b\ge2$.
For the remaining ratios, minimizing the capacity of a fixed losing
family replaces the ratio by an integer or half-integer. Only
$1/2,1,3/2$ remain. The first two reduce directly to equal weights;
a positive splitting identity handles $3/2$.

\paragraph{Relation to prior work.}
Reciprocal biases were already treated by Alon, Emek, Feldman and
Tennenholtz~\cite[remark following Lemma~4.3 in the 2010 conference version]{aeft}:
for every finite nonnegative normalized vector, their random-allocation
coupling gives the non-strict bound at $p=1/k$, for integers $k\ge2$.
This predates the 2020 preprint and 2023 article cited next.
Complementing all bits changes~\eqref{eq:general} into the strict
diagonal upper bound $\Pp_q[\sum_iw_iB_i>q]\le q$, where $q=1-p$.
Fokkink, Meester and Pelekis~\cite[Proposition~4.5]{fmp} already imply
the strict original bound for every weight vector at $p=1/m$, $m\ge4$.
Their Theorem~4.4 also gives the non-strict bound at $p=1/m$, $m\ge3$,
by a threshold limit. Its threshold restriction excludes the generic
diagonal, so it does not directly supply the whole interior interval.
The earlier mean-exceedance literature contains further general bias
subdomains~\cite{ms}; no new universal bias for all weight vectors is
claimed here.

The same question was Problem~3 of \emph{First Proof Second
Batch}~\cite[Sections~3.3 and~5.3]{firstproof}. Its published System~A
submission gives a coloring-and-pairing argument for the non-strict
all-weight bound at $p=2/k$, for integers $k\ge6$~\cite{firstproofA};
the report records a recommendation of minor revisions. The submission
also contains relevant pivot/downset reformulations and local coalescence
identities. It explicitly leaves the full interval $[0,1/3]$ unresolved.
Our conclusion covers that interval for the present restricted shape.

The median estimate used below is due to Kaas and Buhrman~\cite{kaas};
the equal-weight input follows from Doerr~\cite{doerr} and 28 finite
integer comparisons. Reliability propagation is classical~\cite{moore}.
Reflected binomial comparisons also occur in
Fokkink, Papavassiliou and Pelekis~\cite[Lemma~3.2]{fpp}; their
Theorem~1.1 requires an integer-mode right-skewed summand and an
integer-mean left-loaded summand, assumptions not automatic for the
scaled components here. We give the needed reflection argument in full.
The prospective contribution is the complete two-exceptional class
and this integration of classical tools, not a new general median,
reflection or capacity principle. The original Perrin--Redside
article~\cite{pr} remains unread; related-literature coverage and
priority are therefore qualified. The support records the bounded
search, both aiXiv services' partial coverage and exact source scopes.

\section{Binomial inputs and propagation}

Write $\Bin(N,u)$ for a binomial random variable with $N$ trials
and success parameter $u$. We use two precise inputs.

\begin{lemma}[Equal-weight input]\label{lem:equal}
For integers $s\ge1$ and $N\ge3s+1$,
\[
 \Pp[\Bin(N,s/N)>s]\ge s/N.
\]
\end{lemma}
This is the equal-weight lemma of~\cite{one}. To keep its finite
premises inspectable without the earlier paper, Appendix~\ref{app:equal}
recalls the proof and all 28 small comparisons.

\begin{lemma}[Binomial median bound, Kaas--Buhrman]\label{lem:median}
If $X\sim\Bin(n,u)$, an integer median exists, and every such median
$m$ satisfies $|m-nu|\le\max(u,1-u)$.
In particular, $m\ge nu-(1-u)$ when $u<1/2$.
\end{lemma}
We use Theorem~3 of the inspected 1978 preprint~\cite{kaas}.
Here a median satisfies $\Pp[X\le m]\ge1/2$ and
$\Pp[X\ge m]\ge1/2$; an integer median exists at a crossing
of the cumulative probability through $1/2$.

For a fixed increasing family $\mathcal A$ of subsets of a finite set,
write $h(x)=\Pp_x[\mathcal A]$ for the product Bernoulli$(x)$ measure.
\begin{lemma}[Monotone propagation]\label{lem:propagation}
If $0<t\le x<1$ and $h(t)\ge t$, then $h(x)\ge x$.
\end{lemma}
\begin{proof}
Constant families are immediate. Otherwise $0<h(x)<1$.
For the indicator $f$ of $\mathcal A$, variance tensorization gives
\[
 h(x)(1-h(x))=\Var_x(f)
 \le\sum_i\E_x[\Var(f\mid\text{all coordinates except }i)]
 =x(1-x)h'(x).
\]
The last equality follows by conditioning on all other coordinates:
the conditional variance is $x(1-x)$ exactly when coordinate $i$ is
pivotal, and the sum of pivotal probabilities is $h'(x)$.
Tensorization follows by induction from total variance and conditional
Jensen's inequality. Consequently
\[
 \frac{d}{dx}\left(\log\frac{h(x)}{1-h(x)}
                  -\log\frac{x}{1-x}\right)\ge0.
\]
Integrating from $t$ proves the assertion. This is the classical
monotone reliability argument~\cite{moore}.
\end{proof}

These inputs already settle equal normalized weights at every
$0<\alpha<1/3$. Put $s=\lfloor N\alpha\rfloor$.
If $s=0$, one coordinate succeeding has probability $\alpha$ and
strictly exceeds the threshold. Otherwise use Lemma~\ref{lem:equal}
at $t=s/N\le\alpha$, then propagate the fixed event
$\Bin(N,\cdot)>s$. The condition $N\ge3s+1$ follows from $s/N<1/3$.
In particular, this handles $a=0$ in Theorem~\ref{thm:main}.
If $b=0$, the two nonzero weights are $1/2$, and either succeeding
strictly exceeds $\alpha<1/3$.

\section{The three-tail comparison for large ratios}

Let $f_j=\Pp[X=j]$ for $X\sim\Bin(n,p)$ and put $q=1-p$.
The next elementary product comparison is the form we need.

\begin{lemma}[Reflected masses]\label{lem:reflection}
Suppose $0<p<1/2$, $0\le i<j\le n$, and $n>i+j$.
If $c=(i+j+1)/2\le p(n+1)$, then $f_j\ge f_i$.
\end{lemma}
\begin{proof}
Expand $f_j/f_i$ as the product of
$p(n+1-\ell)/(q\ell)$ for $\ell=i+1,\ldots,j$.
Pair indices $c-z$ and $c+z$. The numerator minus the denominator
of the paired factor is
\[
 p^2(n+1-c)^2-q^2c^2+(q^2-p^2)z^2\ge0.
\]
Indeed $p(n+1-c)\ge qc$ by the hypothesis on $c$, and $q\ge p$.
All denominators are positive; any central unpaired factor is at least
one by the same inequality. Multiplication proves the claim.
\end{proof}

\begin{proposition}[Every real ratio at least two]\label{prop:large}
Let $n\ge1$, $d\ge2$ be real, and $0<p<1/3$.
For independent $Y\sim\Bin(2,p)$ and $X\sim\Bin(n,p)$,
\[
 \Pp[dY+X>p(n+2d)]\ge p.
\]
\end{proposition}
\begin{proof}
Set $R=p(n+2d)$, $k_i=\lfloor R-id\rfloor$, and
$T_i=\Pp[X>k_i]$ for $i=0,1,2$.
If $d>R$, one distinguished coordinate already wins, so the
probability is at least $p$. Otherwise $d\le R$ implies
$d\le np/(1-2p)$ and hence $R\le np/(1-2p)<n$.
The desired probability $H$ satisfies
\begin{equation}\label{eq:three}
 H=q^2T_0+2pqT_1+p^2T_2,\qquad
 H-p=q^2T_0+pq(2T_1-1)-p^2(1-T_2).
\end{equation}
The point is to prove $T_1\ge1/2$ and $T_0\ge1-T_2$ separately.

Put $\delta=d(1-2p)-q$. Since $d\ge2$, we have
$\delta\ge1-3p>0$.
Lemma~\ref{lem:median} gives an integer median with
\[
 m\ge np-q=R-d+\delta>R-d.
\]
Thus $m\ge k_1+1$ and $T_1\ge\Pp[X\ge m]\ge1/2$.
This is the use of the quantitative median bound for real $d$.

If $k_2<0$, then $1-T_2=0$ and~\eqref{eq:three} suffices.
Otherwise $R\ge2d\ge4$. For each $u=0,\ldots,k_2$ pair
\[
 i=k_2-u\quad\hbox{with}\quad j=k_0+1+u.
\]
The indices $j$ are distinct and lie in the upper tail, whereas the
indices $i$ exhaust $0,\ldots,k_2$. They satisfy $i<j$ and
\[
 j\le k_0+k_2+1\le2R-2d+1<n,\qquad
 i+j=k_0+k_2+1<n.
\]
For the strict inequality, $p<1/3$ gives $n>3R-2d$, and
$2R-2d+1<3R-2d$ because $R>1$.
The centre is constant across the pairs and obeys
\[
 c=\frac{k_0+k_2+2}{2}\le R-d+1,\qquad
 p(n+1)-c\ge d(1-2p)-q=\delta>0.
\]
Lemma~\ref{lem:reflection} gives $f_j\ge f_i$, so summing
proves $T_0\ge1-T_2$. Finally~\eqref{eq:three} yields
\[
 H-p\ge(q^2-p^2)(1-T_2)\ge0.\qedhere
\]
\end{proof}

\section{Capacity and the remaining ratios}

Fix $a,b>0$ and $0<\alpha<1/3$. If $a>\alpha$ or $b>\alpha$,
one coordinate suffices. Otherwise let $D$ be the family of subsets
whose original weight is at most $\alpha$. This is a downset and
contains all singletons. A subset is described by its number
$i\in\{0,1,2\}$ of distinguished coordinates and its number $j$ of
ordinary coordinates. Let $r_i$ be the largest allowed $j$, or $-1$
if that row is empty. Then $r_0\ge1$, $r_1\ge0$.

\begin{lemma}[Capacity endpoint]\label{lem:capacity}
Among all nonnegative normalized weight vectors, let $t$ be the minimum
of the largest weight assigned to a member of $D$. There is a minimizing
vector with two coordinates $u$ and $n$ coordinates $v$ such that
$2u+nv=1$, $v>0$, and $\rho=u/v$ is zero, an integer, or a half-integer.
Moreover $0<t\le\alpha$; the raw threshold
$r=t(n+2\rho)$ is an integer.
The full threshold downset for this new vector contains $D$.
\end{lemma}
\begin{proof}
The objective is convex, continuous on the simplex, and invariant
under permutations within each class. Averaging a minimizer over
these permutations gives the displayed form. The original weight
vector is feasible, so $t\le\alpha$. Since all singletons lie in
$D$, every normalized vector has objective at least $1/(n+2)$.
Thus $t>0$.

For $v>0$ the objective is
\begin{equation}\label{eq:capacity}
 F(\rho)=\frac{\max_{i:r_i\ge0}(i\rho+r_i)}{2\rho+n}.
\end{equation}
At $v=0$ its value is at least $1/2$ because a distinguished
singleton lies in $D$, so it cannot minimize below $1/3$.
A row is active at $\rho$ when it attains the maximum in
\eqref{eq:capacity}. Between intersections of active rows, $F$ is a linear-fractional
function with derivative of constant sign (possibly zero).
Its minimum can therefore be chosen at $0$ or at an intersection
of active rows. If it is constant on an interval, use an endpoint;
the limit at infinity is
$\max_{i:r_i\ge0} i/2\ge1/2>t$, so it cannot minimize.
At a positive intersection
$\rho=(r_i-r_j)/(j-i)$, the reduced denominator is at most two.
For integer $\rho$, every active value is integral. A noninteger
half-integer breakpoint can only come from rows $0$ and $2$,
which both attain the maximum there. Its value is $r_0$, also integral. At $\rho=0$ the maximum is $r_0$.
The last assertion is exactly the minimizing objective's definition:
every member of $D$ has new weight at most $t$.
\end{proof}

For illustration, the rows $(r_0,r_1,r_2)=(4,2,1)$ with $n=10$
have capacity $t=4/13$ at $\rho=3/2$: rows $0$ and $2$ meet
there and the middle row has value $7/2<4$.
Before their intersection the constant row makes $F$ decrease;
afterwards row $2$ makes it increase. The normalized vector has
two weights $3/26$ and ten weights $1/13$.
The capacity construction explains why a half-integer ratio must
be handled even when a real initial vector has no such ratio.
This is an example of the reduction, not a new all-weight bias claim.

At the capacity vector the strict-tail event is contained in $D^c$.
It is enough to prove its probability at bias $t$ is at least $t$:
Lemma~\ref{lem:propagation} then applies to the fixed increasing event
$D^c$ and returns to the original bias $\alpha$.
If $\rho\ge2$, Proposition~\ref{prop:large} applies directly.
For $\rho=0$, use Lemma~\ref{lem:equal} with $N=n$, $s=r_0$.
The only remaining positive half-integers are $1/2,1,3/2$.
Write $p=t=r/(n+2\rho)$ for the capacity bias in the next lemma.

\begin{lemma}[Small capacity ratios]\label{lem:small}
Let $\rho\in\{1/2,1,3/2\}$, $n\ge1$, and let $r\ge1$ be an
integer with $p=r/(n+2\rho)<1/3$. For independent
$Y\sim\Bin(2,p)$ and $X\sim\Bin(n,p)$,
$\Pp[\rho Y+X>r]\ge p$.
\end{lemma}
\begin{proof}
For $\rho=1$, apply Lemma~\ref{lem:equal} with $N=n+2$.
For the other cases put $q=1-p$, $f_j=\Pp[X=j]$, and
$Q_j=\Pp[X>j]$, with $f_j=0$ outside $0,\ldots,n$.

If $\rho=1/2$, two weights of size one and $n$ weights of size two
have strict threshold $2r$. Their success probability is
\[
 H=Q_r+(2p-p^2)f_r.
\]
Indeed an ordinary count above $r$ always succeeds, a count equal
to $r$ succeeds when at least one distinguished coordinate succeeds,
and a count below $r$ never succeeds. Replacing the two units by
one weight of size two gives
$E=Q_r+pf_r=\Pp[\Bin(n+1,p)>r]$.
Hence $H-E=pqf_r\ge0$, and $E\ge p$ by
Lemma~\ref{lem:equal}, since $p=r/(n+1)<1/3$.

If $\rho=3/2$, conditioning on $Y$ gives
\[
 H=q^2Q_r+2pqQ_{r-2}+p^2Q_{r-3}.
\]
Compare this with $E=\Pp[\Bin(n+3,p)>r]$, obtained by
splitting the distinguished group into three unit coordinates.
Expanding $E=q^3Q_r+3pq^2Q_{r-1}+3p^2qQ_{r-2}+p^3Q_{r-3}$
and subtracting gives
\begin{equation}\label{eq:split}
 H-E=pq\{q(2f_{r-1}-f_r)+pf_{r-2}\}.
\end{equation}
Because $n+3\ge3r+1$, we have $n\ge3r-2\ge r$.
Thus $f_{r-1}>0$ and
\[
 \frac{f_r}{f_{r-1}}
 =\frac{n-r+1}{r}\frac p q
 =\frac{n-r+1}{n+3-r}<1.
\]
The right side of~\eqref{eq:split} is positive, including $r=1,2$
by the zero-mass convention. Lemma~\ref{lem:equal} gives
$H>E\ge p$. The comparison is specific to this threshold and bias;
no general splitting order is asserted.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:main}]
For $a,b>0$ and $0<\alpha<1/3$, remove the singleton-winning
cases as above and choose the capacity vector of
Lemma~\ref{lem:capacity}. Its strict event has probability at least
$t$ by Proposition~\ref{prop:large}, Lemma~\ref{lem:small}, or the
equal-weight input. It is contained in $D^c$, so
$\Pp_t[D^c]\ge t$. Propagation gives $\Pp_\alpha[D^c]\ge\alpha$,
which is exactly the original strict-exceedance assertion.
The zero-weight cases were settled in Section~2; $p=0$ is immediate.

For $p=1/3$, fix the weights and the family $\mathcal U$ of subsets
with weight at least $1/3$. There are finitely many subset sums.
For $x<1/3$ sufficiently close to $1/3$, strict exceedance above
$x$ is exactly $\mathcal U$. Its product-measure probability is a
polynomial in $x$. Taking $x\uparrow1/3$ gives
$\Pp_{1/3}[\mathcal U]\ge1/3$, the non-strict endpoint claimed.
\end{proof}

The endpoint convention matters. Three weights $1/3$ belong to this
class, and at $p=1/3$ the strict probability is $7/27<1/3$, whereas
the non-strict probability is $19/27$. The same equal-weight example
has non-strict probability $3p^2-2p^3<p$ when $1/3<p<1/2$.
Thus the class-wide initial interval cannot be enlarged beyond $1/3$.
These are inherited equal-weight obstructions from Milojevi\'c and
Sudakov's Proposition~7~\cite{ms}.

\section{Scope, further extensions, and assurance}

\paragraph{Scope and further directions.}
Theorem~\ref{thm:main} covers all real nonnegative $a,b$ with $2a+nb=1$,
including degeneracies, and every finite $n\ge1$.
Corollary~\ref{cor:union} uses the earlier one-pivot result only for
the singleton class. Two unequal exceptional coordinates, two value
classes both of multiplicity at least three, and arbitrary weights
remain outside the new claim. The strict-event lower bound is attained:
for any $0<p<1/3$, set $n=1$, $a=p/2$ and $b=1-p$. Since $b>p$
and $2a=p$, strict success occurs exactly when the ordinary coordinate
succeeds, with probability $p$. For this tied vector, the non-strict
probability is $p+(1-p)p^2$. No uniform positive surplus is asserted.
Those larger convolutions are separate open directions, not consequences
of the finite checks or of a sign-definite merging rule.

\paragraph{Research standard, status and verification.}
The author uses his own published \emph{AI Assisted Mathematical
Research Public Release Standard} (AIM-R), v2.6 Accepted~\cite{aimr},
as a research and verification protocol; it is not external accreditation.
Theorem~\ref{thm:main} and its new analytic components retain candidate
status. The conventional proof is given here, including the completeness
of the 28 finite premises in Appendix~\ref{app:equal}.
Participating AI examination included a statement-only attack followed
by a proof-aware audit of the analytic integration. Exact finite checks
cover the small premises and selected identities and boundary cases.
The latter are diagnostics, not a proof of the unbounded parameter range.
The Public Research Assurance Record maps these scopes and the remaining
human/mechanical coverage gap; the work is not formalized.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted with proof development, programming, literature
assessment, examination and exposition; inherited one-pivot work includes
Claude (Anthropic) assistance. Claude provided adversarial AI review
of R1; the support records its scope and the affected R2 checks.
The supporting report records the actual
scope of participating AI checks and manuscript readability examination.
Robert Barritz directed scope and verification and retains publication
and correction responsibility. No qualified human mathematical examination
is recorded; AI examination supplies no human reading.

\paragraph{Tools and computational resources.}
The checks use Python integer and rational arithmetic and the standard
library. No solver, accelerator, network or external AI service is needed
to reproduce them. LaTeX produces the article. Exact software versions,
scoped costs and checker controls are recorded in the report.

\paragraph{Reproducibility and supporting material.}
The accompanying \file{two_exceptional_support_r2.zip}, Version~1,
contains this exact PDF, its LaTeX source, \file{README.md},
\file{PUBLIC_RESEARCH_ASSURANCE_RECORD.md}, the coverage matrix, and the
\emph{Verification and Reproducibility Report}. The report filename is\par
\noindent{\small\file{VERIFICATION_AND_REPRODUCIBILITY_REPORT.md}}.
The guide distinguishes integrity checks, the finite proof premises,
and the diagnostic replay. A specialist can inspect the argument and
these artifacts without access to the original AI conversations.

\paragraph{Reuse and declarations.}
Original material is offered under CC0~1.0 Universal; cited third-party
work retains its own rights. The support rights map records provenance
and excludes redistribution of third-party source PDFs.

\paragraph{Corrections.}
Use \href{https://tally.so/r/XxVr7O}{\texttt{https://tally.so/r/XxVr7O}},
identifying the edition and affected statement. Released editions will
be preserved and substantive corrections linked to affected versions.
The supporting Control Sheet records responsibility and the protocol's
response process.

\appendix
\section{The equal-weight input and its finite premises}\label{app:equal}

For completeness we recall the argument of~\cite[Lemma~6]{one}, using
Doerr~\cite[Lemma~8 and Theorem~10]{doerr}. The former gives, for
$1/N\le u<1$ and $s=\lfloor Nu\rfloor$ with $1\le s<N$,
\[
 \Pp[\Bin(N,u)>Nu]>
 \frac12-\sqrt{\frac{N}{2\pi s(N-s)}}.
\]
The latter gives the lower bound $1/4$ when
$\log(4/3)/N\le u<1$. At $u=s/N$, $N\ge3s+1$, and $s\ge9$,
the first bound, using $N/(N-s)<3/2$, is greater than
\[
 \frac12-\sqrt{\frac3{4\pi s}}
 \ge\frac12-\sqrt{\frac1{12\pi}}>\frac13>\frac sN;
\]
the penultimate inequality uses $\pi>3$.
For $1\le s\le8$ and $N\ge4s$, the second bound is at least
$s/N$, since $s\ge1>\log(4/3)$.
The remaining pairs are exactly $2\le s\le8$,
$3s+1\le N\le4s-1$, numbering $1+2+\cdots+7=28$.

Define the integer
\[
 A_{N,s}=\sum_{j=s+1}^{N}\binom Nj s^j(N-s)^{N-j}-sN^{N-1}.
\]
Then $A_{N,s}/N^N=\Pp[\Bin(N,s/N)>s]-s/N$.
For each row below and every indicated $N$, exact integer arithmetic
gives $1000A_{N,s}\ge cN^N$.
\begin{center}
\begin{tabular}{@{}rrr@{}}\toprule
$s$ & $N$ & $c$\\\midrule
2 & 7 & 35\\
3 & 10--11 & 50\\
4 & 13--15 & 61\\
5 & 16--19 & 69\\
6 & 19--23 & 75\\
7 & 22--27 & 81\\
8 & 25--31 & 85\\\bottomrule
\end{tabular}
\end{center}
The support includes the exact integer comparisons and a transparent
checker. This finite list completes the proof of Lemma~\ref{lem:equal}.

\end{document}